\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=237mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Shifted products with varying exponents]{Shifted perfect powers and the size of\\ Diophantine tuples with varying exponents}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.shifted-perfect-powers-diophantine-tuples}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Shifted perfect powers and the size of Diophantine tuples with varying exponents},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIIa}}
\begin{document}
\begin{abstract}
Let $M(n)$ denote the supremal size of a set of positive integers
for which $ab+n$ is a positive perfect power for distinct elements
$a,b$. The exponent may vary. A fivefold truncated Vojta inequality
and uniformity in genus two give
$M(n)\ll\pi(K)^2+200^{s_K(n)}$ for every integer $K\ge4$, where
$s_K(n)$ counts the prime orders of $n$ exceeding $K/2$.
With truncated inequalities on products of arbitrary fixed dimension
and uniformity in genera five and ten we prove
$M(n)\ll_\epsilon (1+D(n))^{1+\epsilon}$, where
$D(n)=\max_{p\mid n}\omega(v_p(n))$ and $D(\pm1)=0$.
The latter bound also holds using genus two in place of both genera.
The maximum for either sign and $1\le |n|\le X$ is then
$(\log\log X)^{1+o(1)}$, even with vertices bounded by $X$.
We obtain a common divisor condition on many valuations of $n$
and a sharp constant for products along normalized geometric
progressions under a single rational $abc$ estimate.
The lower constructions are unconditional.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIIa}{Shifted products with varying exponents}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
For a fixed exponent $p$, a set of integers with all pair products
in the translate of the $p$th powers leads to one family of algebraic
curves. Allowing each edge of the complete graph to choose its own
exponent removes this uniformity. We show that a bound for the size
of the set can be expressed in terms of the orders of the primes
dividing the shift. We study both the magnitudes of these orders
and the numbers of distinct prime divisors of the orders themselves.

Throughout, $v_p$ denotes the normalized additive valuation, so
$v_p(p)=1$. We use natural logarithms. A positive perfect power is
an integer $t^r$ with integers $t\ge1$ and $r\ge2$.

\label{sec:shprod}
For an integer $n\ne0$ put
$E(n)=\max\big(\{v_p(n):p\mid n\}\cup\{0\}\big)$.
Write $M(n)$ for the supremum of $|A|$ over finite
$A\subset\mathbb Z_{>0}$ such that $ab+n$ is a positive perfect power
for every two distinct $a,b\in A$. We include $1$. The exponent
may depend on the pair. For two finite sets of positive integers
the bipartite version imposes the condition on all cross pairs,
including coinciding entries if the sets overlap. Let $M_{\rm bi}(n)$
be the supremum of the smaller size in this version.
Write $M_*(n)=\max(M(n),M_{\rm bi}(n))$ and let $\pi(x)$ be
the prime counting function.

\begin{hypothesis}[Uniformity in genus two]\label{sh:U2}
There exists a finite constant $B_2$ such that
$\#C(\mathbb Q)\le B_2$ for every smooth projective geometrically
integral curve $C$ of genus two over $\mathbb Q$.
\end{hypothesis}

\begin{theorem}\label{thm:shprod}
Assume the truncated Vojta inequality specified in \eqref{sh:V}
below and Hypothesis~\ref{sh:U2}. Then
\begin{align}
 M(n)&\ll \big(1+\pi(2E(n))\big)^2,\label{sh:depth}\\
 \max_{1\le |n|\le X}M(n)&\ll \frac{(\log X)^2}{(\log\log X)^4}
 \qquad(X\ge e^e).\label{sh:height}
\end{align}
In particular $M$ is bounded on every family of shifts with bounded
prime orders, including all squarefree shifts of either sign.
For every fixed real $u>0$,
\[
 \frac1X\sum_{1\le n\le X}\big(M(n)^u+M(-n)^u\big)\ll_u 1 .
\]
The same bounds apply to the smaller size of two sets of positive
integers for which every cross product shifted by $n$ is a positive
perfect power.
\end{theorem}

B\'erczes, Dujella, Hajdu and Luca~\cite[Theorems~2 and~4, Remark~2]{BDHL}
proved finiteness for a fixed shift under $abc$. For positive
shifts and vertices bounded by $X$, their unconditional construction
gives size $\gg(\log\log X/\log\log\log X)^{1/3}$.
Croot and Yip~\cite[Theorem~2.2 and Corollary~2.3]{CY} give an unconditional finite-height bound
$\exp(O((\log\log X)^2))$ when the vertices also lie in $[1,X]$.
For unrestricted heights their Theorem~2.17 gives a bound
of the same exponential shape in $|n|$ under rational $abc$.
Their Corollary~2.18, assuming also a special Lander--Parkin--Selfridge
conjecture and uniformity, gives $O((\log X/\log\log X)^2)$ for
shifts up to $X$. The improvement of two powers of $\log\log X$
here uses different hypotheses. We do not use the equal-sums
conjecture.
Our bounds are conditional and not explicit. The main step is to treat
\emph{all} large exponents as one class without a common exponent.

\begin{theorem}\label{sh:sparse}
Assume the hypotheses of Theorem~\ref{thm:shprod}. For any integer
$K\ge4$ put $s_K(n)=\#\{p:v_p(n)>K/2\}$. Then
\[
 M(n)\ll\min_{K\ge4}
       \left(2^{s_K(n)}\pi(K)^2+3^{s_K(n)}\right).
\]
For any fixed $K$ the corresponding estimate still holds when
each shifted product is allowed to be any positive $K$-full integer
or a positive perfect power. Here $K$-full means that every positive
prime order is at least $K$. In particular, one may take $K=4$
for an absolute bound whenever only a bounded number of primes have
order at least three in the shift.
\end{theorem}

The parameter $K$ can be chosen after inspecting the shift.
For instance, for $n=\pm p^a q^b m$ with arbitrary distinct primes
$p,q$, arbitrary positive $a,b$ and cube-free $m$ coprime to $pq$,
the bound is absolute, even if both $a$ and $b$ tend to infinity.
The proof uses the freedom to select both sides from a single tuple.
The next result gives a different estimate for two unrelated sets.
It avoids multiplying the term $\pi(K)^2$ by any cost depending on $s$.

\begin{theorem}[Two sets and the distribution of deep orders]\label{sh:robust}
Under the hypotheses of Theorem~\ref{thm:shprod}, for every
integer $K\ge4$ and $s=s_K(n)$,
\[
 M_*(n)\ll \pi(K)^2+200^s .
\]
The bound at a given $K$ also holds if positive $K$-full numbers
are admitted alongside positive perfect powers. Consequently, as
$X\to\infty$,
\[
 \max_{1\le |n|\le X}M_*(n)\ll
 \frac{(\log X)^2}{(\log\log X)^4(\log\log\log X)^2}.
\]
For sets of common size $N$ and any $0<\rho\le1$, if at least
$\rho N^2$ pairs are admitted then
$N\ll \rho^{-5}+\rho^{-2}(\pi(K)^2+200^s)$.
\end{theorem}

\subsection{Factoring the prime orders}
Write
\[
 D(n)=\max_{p\mid n}\omega(v_p(n)),\qquad D(1)=D(-1)=0,
\]
where $\omega(e)$ is the number of distinct prime factors of $e$.
Thus $D(n)$ measures the prime factors of a \emph{single exponent}
in the factorization of $|n|$. For $\sigma\in\{-1,1\}$ let $f_\sigma(X)$
be the maximal tuple size with vertices at most $X$ and a shift
satisfying $1\le \sigma n\le X$.

For the next result we allow truncated inequalities in all fixed
dimensions. The precise version (V) is Hypothesis~\ref{bb:V}.
We use either (U), Hypothesis~\ref{bb:U} in genera five and ten,
or Hypothesis~\ref{sh:U2}.
Each choice suffices separately.

\begin{theorem}\label{bb:main}
Assume \textup{(V)} and either \textup{(U)} or
Hypothesis~\ref{sh:U2}. For each $\epsilon>0$,
\[
 M(n)+M_{\rm bi}(n)\ll_\epsilon (1+D(n))^{1+\epsilon}.
\]
Consequently, for either sign, as $X\longrightarrow\infty$,
\[
 \frac{\log f_\sigma(X)}{\log\log\log X}\longrightarrow1,
 \qquad
 \frac{\log\max_{1\le\sigma n\le X} M(n)}
      {\log\log\log X}\longrightarrow1 .
\]
The same limits hold for the corresponding bipartite maxima.
The lower estimates used in these limits are unconditional.
\end{theorem}

For instance, take $n_t=(p_1\cdots p_t)^{2^t}$ with the $p_i$
distinct primes and $t\ge1$. Then $D(n_t)=1$.
For $K<2^{t+1}$ the term $200^{s_K(n_t)}$ equals $200^t$.
For $K\ge2^{t+1}$ we have $\pi(K)\ge\pi(2^{t+1})$.
Thus even the infimum in $K$ of the upper bound of
Theorem~\ref{sh:robust} grows, whereas Theorem~\ref{bb:main}
gives an absolute bound. Conversely, the former theorem controls
all signed prime powers, including those with unbounded $D(n)$.

For any fixed $C>0$, Theorem~\ref{bb:gcd} forces the valuations
at $C\log N$ or more distinct primes to share a divisor with at least
$N^{1-\delta}$ distinct prime factors, for each fixed $0<\delta<1$
and all sufficiently large $N$. A fixed positive proportion of
qualifying pairs suffices, and we give a version for sparser graphs.
Theorem~\ref{bb:sharp} gives an asymptotic with leading constant
for a normalized geometric family. Its upper estimate uses only
a single $abc$ exponent.
\subsection*{Relation to earlier and concurrent work}
The archived abstract of the withdrawn manuscript deposited by
Alderliefste~\cite{Ald26} reports an explicit version of the
varying-exponent bound in~\cite[Theorem~2.17]{CY} assuming announced
height and uniformity results. We cite this as historical context
only. The distinction between a size bound and a valuation bound
is visible already on squarefree shifts of unbounded size. A bound that
depends on $E(n)$ is then absolute, even if $|n|$ tends to infinity.
Here the estimate in terms of $E(n)$ and the maximum over shifts
up to $X$ use different choices of cutoff. The latter does not
follow merely by inserting $E(n)\le\log X/\log 2$ into the former.
The use of a product of linear forms to produce a single
superelliptic curve already appears in~\cite[Remark~2.12]{CY}
for a fixed exponent at least four. For cubes the three-factor
product with all multiplicities one would have genus one.
Multiplicity two at the last factor below keeps infinity ramified
and gives genus two. For Theorems~\ref{thm:shprod}--\ref{sh:robust} we need
uniformity only for these cubic covers and the split quintic double covers, together with
\eqref{sh:V}. We make no claim of effective constants.

The truncated height input is kept explicit here.
The project documentation~\cite{Scope383} for the OpenAI
preprint~\cite{OV26} describes a bounded-degree truncated inequality
counting each prime of contact once. Its rational degree-one case
has zero field-discriminant term. Applied to the marked products below, it would give
both \eqref{sh:V} and (V) of Section~\ref{sec:brr}.
The uniformity inputs require a further implication, given in
Lemma~\ref{sh:transfer}. We keep the inputs conditional throughout.
No formal verification of the external proof or these transfers
is asserted here.

\subsection{Proof strategy and dependencies}
We use the truncated counting function of Vojta~\cite{V} on one fixed
fivefold. The five inputs can be chosen independently. If an entire
Cartesian power is exceptional, separate interpolation bounds the
number of choices in each coordinate. The application to diagonal
curves uses common congruences of local orders. For shifted products
the orders need not be congruent, so we first isolate large prime
powers dividing $n$. A counting argument on a bipartite graph then
combines the remaining exponents. For Theorem~\ref{sh:sparse} the additional step
is to order the vertices by a single sum of local valuation deficits.
For Theorem~\ref{sh:robust}, a second argument partitions pairs into
rectangles and sums a three-halves power of their sizes. We use
genus two only for squares and cubes, via cyclic covers.

For Theorem~\ref{bb:main} the colors are the products $ab/n$.
Sufficiently large intersections of the prime supports
force a polynomial constraint on ordered pairs of colors. We use this to separate the colors into a bounded
number of classes, each excluding a cycle with distinct colors.
An estimate on each row or column of the incidence matrix then
places many exponents among the divisors of one $v_p(n)$.
None of these implications uses the exclusion of primitive
three-term power sums in Beal's conjecture.

\section{One truncated inequality for five points}
For $x\in\mathbb Q\setminus\{0,1\}$ write $x=u/v$ in lowest terms,
$v>0$, and put
\[
 h(x)=\log\max(|u|,v),\qquad
 m_p(x)=v_p\big(uv(v-u)\big).
\]
The three entries are pairwise coprime and
$\sum_p m_p(x)\log p\le 3h(x)+\log2$.
For five such points put $H=\sum_{i=1}^5 h(x_i)$ and
$R=\sum_{p:\sum_i m_p(x_i)>0}\log p$.
We assume that there is a nonzero polynomial
$P\in\mathbb Q[X_1,\ldots,X_5]$ and a constant $C$ such that
\begin{equation}\label{sh:V}
 P(x_1,\ldots,x_5)\ne0\quad\Longrightarrow\quad
 \frac{39}{40}H\le R+C.
\end{equation}
This is the truncated Vojta inequality for rational points on
$(\mathbb P^1)^5$ with the reduced union of the three coordinate
fibres $0,1,\infty$ in each factor. The divisor has simple normal
crossings. The log canonical bundle is $\mathcal O(1,1,1,1,1)$ and
truncation of the total intersection counts each prime once.
Any polynomial vanishing on the exceptional set in the affine chart
and not identically zero suffices. A finite set of omitted primes changes the truncated sum
by at most the sum of their logarithms. The assertion needed here is exactly \eqref{sh:V}, for this fixed
loss and this variety.

\begin{lemma}[Passage to uniformity]\label{sh:transfer}
Suppose that for every positive-dimensional smooth projective
variety $Y$ of general type over a number field $F$, every ample
divisor $A$ and every $\eta>0$, one has
$h_{K_Y}(P)\le\eta h_A(P)+O(1)$ for $P\in Y(F)$ off a proper
closed subset. Then Hypothesis~\ref{sh:U2} and the genus-five
and genus-ten bounds in Hypothesis~\ref{bb:U} follow.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{sh:transfer}]
The canonical divisor is big. By Kodaira's lemma, for some positive
integer $d$ there is an effective divisor $E$ with $dK_Y\sim A+E$.
Off the support of $E$, the lower bound $h_E\ge-O(1)$ gives
$h_A\le d h_{K_Y}+O(1)$. With $\eta=1/(2d)$ the assumed estimate
therefore implies $h_A\le h_A/2+O(1)$ outside a proper closed set.
Northcott's theorem gives only finitely many $F$-points there.
This is weak Bombieri--Lang, since one may pass to a smooth
projective model and restrict to the open set where the birational
map is an isomorphism. The uniformity theorem of Caporaso, Harris
and Mazur~\cite{CHM} now applies to curves over $\mathbb Q$ of
each fixed genus at least two.
\end{proof}
The premise above is the empty-boundary, degree-one case of
the truncated inequality over number fields. Neither this premise
nor the full conjecture is needed if the corresponding uniformity
bounds and product inequalities are assumed directly.

\begin{lemma}[Interpolation]\label{bb:grid}
Let $P$ be a nonzero polynomial over $\mathbb Q$ in $m$ variables,
of degree at most $d$ in each variable. For any $T\subseteq\mathbb Q$
of size exceeding $d$, $P$ is nonzero at some point of $T^m$.
If $m=2r$ and a nonempty finite simple graph on rational numbers
has minimum degree greater than $d$, there are $r$ ordered edges
$(x_i,y_i)$ on which $P(x_1,y_1,\ldots,x_r,y_r)\ne0$.
Edges may repeat.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{bb:grid}]
After fixing the first $i-1$ entries with specialization still nonzero,
expand the resulting polynomial in the variables following the $i$th.
At least one coefficient is a nonzero polynomial in the $i$th variable
of degree at most $d$. Excluding its roots forbids at most $d$ values.
Take the next entry from $T$, or in the graph case from the vertex set
at odd steps and the neighbors of the preceding vertex at even steps.
All these sets have at least $d+1$ elements. Induction finishes both
constructions.
\end{proof}

\begin{lemma}\label{lem:cart}
Suppose every five-tuple from $T\subset\mathbb Q\setminus\{0,1\}$
satisfies $R\le\theta H+B$ with $B\ge0$ and $\theta<39/40$.
Under \eqref{sh:V} we have
\[
 |T|\ll_\theta \exp\left(\frac{2B}{5(39/40-\theta)}\right).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:cart}]
Remove the rationals of height at most
$(B+|C|)/(5(39/40-\theta))$. Their number is bounded as claimed by
counting possible numerators and denominators. On the fifth Cartesian
power of the remaining set we have $(39/40-\theta)H>B+|C|$,
so $P$ vanishes at each point of that product. The remaining
size is at most the maximum of the degrees of $P$ in an individual
variable by Lemma~\ref{bb:grid}.
\end{proof}

\section{Diagonal curves of unbounded genus}
\begin{proposition}\label{prop:shdiag}
Under \eqref{sh:V}, the number of rational solutions to
\[
 A x^r+B y^s=1,\qquad A,B\in\mathbb Q^\times,\qquad r,s\ge2
\]
is bounded by an absolute constant simultaneously for all
$r,s,A,B$ with $1/r+1/s+1/\operatorname{lcm}(r,s)<1$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:shdiag}]
The solutions on an axis contribute at most four. Take
$T$ to be the values $z=A x^r$ with $1-z=B y^s$ and $xy\ne0$.
Each value lifts to at most four rational points.
The orders $v_p(z)$ are congruent modulo $r$ throughout $T$, and
$v_p(1-z)$ are congruent modulo $s$.
In a tuple of five points assign their contacts with $0,1,\infty$
the respective weights
\[
 \lambda_0=1/\min(r,5),\quad
 \lambda_1=1/\min(s,5),\quad
 \lambda_\infty=1/\min(\operatorname{lcm}(r,s),5).
\]
At a prime $p$ a positive contact is a positive order of $z$,
a positive order of $1-z$, or a pole of both, respectively. These
cases are disjoint. For each prime meeting the boundary the sum
over all points of the contact orders times their weights is at
least one. Indeed, if all points meet it, all five
weights are at least $1/5$. If one misses it, the two congruences
have residue zero. A contact at zero then has order divisible by $r$,
one at one by $s$, and a pole by both, since at a pole the two
valuations coincide. To see why the weights sum to at most $9/10$, consider the possibilities
after ordering $r\le s$. The ranges are $r=2,s\ge5$, $r=3,s\ge4$,
and $r\ge4$. In the first range the sum is $1/2+1/5+1/5$.
In the second it is at most $1/3+1/4+1/5$, since the least
common multiple is at least six. The last range costs at most
$3/4$. Bounding separately the logarithms of $|u|,|v-u|,v$
gives $R\le9H/10+O(1)$. Apply Lemma~\ref{lem:cart}.
\end{proof}

\section{Two anchors without a common exponent}
Call a positive integer $K$-full if all its positive prime orders
are at least $K$. This includes the integer $1$.
\begin{proposition}\label{prop:shfull}
Assume \eqref{sh:V}. For distinct positive integers $a_1,a_2$, let
$J_K$ denote the number of positive integers $b$ for which both
$a_1 b+n$ and $a_2 b+n$ are $K$-full. For every integer $K\ge4$,
\[
 J_K\ll\exp\left(\frac{64}{K}
          \sum_{p:\,v_p(n)>K/2} v_p(n)\log p\right).
\]
For $K\ge8$ the constant $64$ can be replaced by $64/5$.
All implied constants are absolute.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:shfull}]
Order $a_1<a_2$, write $a_i=g c_i$ where $(c_1,c_2)=1$ and set
$D=c_2-c_1>0$. For a neighbor $b$ define $U_i=g c_i b+n$ and
\[
 x_b=\frac{c_2U_1}{Dn},\qquad 1-x_b=-\frac{c_1 U_2}{Dn}.
\]
The map $b\mapsto x_b$ is injective. Put $S=\{p:v_p(n)>K/2\}$
and $L=\sum_{p\in S}v_p(n)\log p$.

Consider a prime $p\notin S$ and write $e=v_p(n)$, $w=v_p(gb)$.
The following analysis applies at each neighbor.
If $p\mid c_2$ and $e=0$, the numerator of the reduced $x_b$
is divisible by $p^{v_p(c_2)}$. If $p\mid c_2$ and $e>0$, the two
summands in $U_2$ must have equal order since a smaller order would
lie strictly between zero and $K$. Thus $w+v_p(c_2)=e$.
As $w<e$, the order of $U_1$ equals $w$ and hence $w=0$.
The order of $1-x_b$ is at least $K-e\ge e=v_p(c_2)$.
Interchanging $c_1,c_2$ interchanges the roles of the two functions.
In particular all these primes meet the boundary at every neighbor.

Suppose now $p\nmid c_1 c_2$. If $p$ divides either $U_i$, we must
have $w=e$. Otherwise its positive order would be
$\min(w,e)\le K/2<K$.
As $U_2-U_1=gbD$, if $e+v_p(D)>0$ the other entry is then also
divisible by $p$, and consequently $e+v_p(D)\ge K$.
If $e+v_p(D)=0$, all positive contact orders come from the two
$K$-full entries and are at least $K$. If $e+v_p(D)>0$ and
neither entry is divisible by $p$, both fractions have a pole.

Consequently among any five points the primes outside $S$ that meet
the boundary but have total order less than four must satisfy
$v_p(D)\ge K-e\ge K/2$. Indeed, a prime meeting fewer than four
points must miss one, so a denominator of positive order in the
second case must cancel there. Cancellation implies that both
$U_i$ are divisible by $p$, so the bound on $e+v_p(D)$ applies.
The case $e+v_p(D)=0$ already costs at least four contacts.
The total logarithmic cost of these exceptional primes is
at most $(2/K)\log D$.

We bound the size of $D$ without charging the full shift. Write
$x_b=u/v$ in lowest terms. Outside $S$ the entire part of $c_2$
divides $u(v-u)$ by the first calculation. At $p\in S$ dividing $c_2$
the denominator $Dn$ removes at most $v_p(n)$ from its order.
Thus $\log D\le\log c_2\le 2h(x_b)+\log2+L$ at every neighbor.
Averaging over five points and using $\sum_{p\in S}\log p\le2L/K$
gives
\[
 R\le \frac{3H+5\log2}{4}+\frac{2\log D}{K}+\frac{2L}K
 \le \left(\frac34+\frac4{5K}\right) H+\frac{4L}K+O(1).
\]
Here $R$ counts each prime at most once. A prime with at least
four total contacts is paid for by a quarter of the sum of their
multiplicities. A prime with fewer contacts is paid for by the
exceptional part of $n$ or by the indicated power of $D$. These
upper bounds allow overlap, which can only increase the right
side. The coefficient of $H$ is at most $19/20$ for $K\ge4$ and at most
$17/20$ for $K\ge8$. Applying Lemma~\ref{lem:cart}, the constants
obtained in the exponential are $64$ and $64/5$ respectively.
\end{proof}

\section{Combining the exponents}\label{sec:combine}
\begin{lemma}[Counting common neighbors]\label{sh:count}
In a bipartite graph with both sides of size at most $N$, suppose
each $s$ distinct vertices of the first side have at most $J$
common neighbors. For an integer $s\ge2$ the edge count is at most
\[
             (s-1)N+J^{1/s}N^{2-1/s}.
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{sh:count}]
Let $d_b$ be the degree of the second-side vertex $b$.
Counting an ordered list of $s$ distinct neighbors and its center gives
$\sum_b (d_b)_s\le JN^s$, where
$(d)_s=d(d-1)\cdots(d-s+1)$ is zero for $0\le d<s$.
Since $(d)_s\ge \max(0,d-s+1)^s$, H\"older's inequality gives
\[
 \sum_b d_b\le (s-1)N+N^{1-1/s}\Big(\sum_b(d_b)_s\Big)^{1/s}
 \le (s-1)N+J^{1/s}N^{2-1/s}.\qedhere
\]
\end{proof}

\begin{lemma}[Fixed exponents and genus two]\label{sh:fixed}
For $p$ prime, join two positive integers $a,b$ when $ab+n$
is a positive $p$th power. The common neighborhood of any $s$
distinct first-side vertices has bounded size in the following cases,
with absolute constants independent of $n,p$ and the vertices.
\[
\begin{array}{ccc}
 p & s & \text{input}\\ \hline
 p\ge5 &2 & \eqref{sh:V}\\
 2 &5& \text{Hypothesis~\ref{sh:U2}}\\
 3 &3& \text{Hypothesis~\ref{sh:U2}}
\end{array}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{sh:fixed}]
For $p\ge5$, take $a_1<a_2$ and write $a_i=g c_i$,
$D=c_2-c_1$ as in Proposition~\ref{prop:shfull}. Substitute
$U_1=x^p$, $U_2=y^p$ into
$c_2 U_1/(Dn)-c_1U_2/(Dn)=1$ and use
Proposition~\ref{prop:shdiag} with $r=s=p$. Its condition reads
$3/p<1$. Each rational pair $(x,y)$ determines $b=(x^p-n)/a_1$,
so the resulting bound is uniform in the two anchors, $p$ and $n$.

For $p=2$ take $s=5$ distinct anchors and put $L_i(b)=a_i b+n$.
If all the $L_i(b)$ are squares, then $b$ lifts to a point on
\[
              Y^2=\prod_{i=1}^5 L_i(b).
\]
For $p=3$ take $s=3$ distinct anchors. The corresponding cover is
\[
              Y^3=L_1(b)L_2(b)L_3(b)^2 .
\]
The right sides have simple zeros and hence are not $p$th powers
even over $\overline{\mathbb Q}(b)$. Each of the two covers is
therefore geometrically integral. The finite zeros are distinct
because $n\ne0$. Their multiplicities and the pole orders $5,4$
at infinity are all prime to the corresponding $p$. These and only
these points ramify, each totally. For the smooth projective models
Riemann--Hurwitz gives respectively $2g-2=-4+6=2$ and
$2g-2=-6+4\cdot2=2$. Since the entries are positive the points
in question are on the nonsingular affine locus. Uniformity in
genus two bounds the number of distinct $b$ in both cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shprod}]
Consider two sets of $N$ distinct positive integers and the
bipartite graph of pairs with $ab+n$ a positive perfect power.
Allow the sets to overlap. Fix $K\ge4$. Every such edge belongs
either to the graph of $K$-full entries or to a graph of
$p$th powers for a prime $p<K$, by choosing a prime factor of
any exponent witnessing the perfect power. We may overcount.

Apply Lemmas~\ref{sh:count} and~\ref{sh:fixed} to the fixed
powers. For the $K$-full graph use Lemma~\ref{sh:count} with $s=2$
and $J$ given by Proposition~\ref{prop:shfull}.
For a set
counted by $M(n)$ use two copies, obtaining at least $N(N-1)$
edges. For a complete bipartite example reduce both sides to
the smaller size. In both cases
\[
 N(N-1)\ll N^{9/5}
   +\big(1+\pi(K)+\sqrt{J}\big)N^{3/2},
\]
where the square and cube terms are $O(N^{9/5})$ and
$O(N^{5/3})$, and there are at most $\pi(K)$ other power graphs.
Absorbing the first term for large $N$ and dividing by $N^{3/2}$ yields
$N\ll1+\pi(K)^2+J$.

For \eqref{sh:depth}, choose $K=\max(4,2E(n))$, so the set
$S=\{p:v_p(n)>K/2\}$ is empty and $J=O(1)$.
For \eqref{sh:height}, take $K=\lceil64\log X/\log\log X\rceil$.
For large $X$ we have $K\ge8$. The inequality
$\sum_{p\in S}v_p(n)\log p\le\log X$ gives
$J\ll (\log X)^{1/5}$. The prime number theorem gives
$\pi(K)\ll\log X/(\log\log X)^2$. Finally for $j\ge2$ the number of
positive $n\le X$ with $E(n)\ge j$ is at most
$X\sum_p p^{-j}\ll X 2^{-j}$. Equation~\eqref{sh:depth} bounds the
contribution of depth $j$ after division by $X$ by
$O_u(2^{-j}(1+2j)^{2u})$ for either sign. The series converges,
and depths zero and one make a bounded contribution.
\end{proof}

\begin{proposition}[Prescribing the unscaled vertices]\label{sh:any}
Given any finite set of distinct positive integers $b_i$ and
any distinct odd primes $p_{ij}$ indexed by its unordered pairs,
there is a positive integer $t$ such that
$(tb_i)(tb_j)+t^2$ is a $p_{ij}$th power for each $i<j$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{sh:any}]
For each prime $\ell$ dividing $\prod_{i<j}(b_i b_j+1)$ impose
\[
   2e_\ell\equiv-v_\ell(b_i b_j+1)\pmod{p_{ij}}\qquad(i<j).
\]
Each modulus is odd, and the moduli are pairwise coprime. The
Chinese remainder theorem gives simultaneous nonnegative solutions.
Set $t=\prod_\ell\ell^{e_\ell}$. For every $i<j$ the prime orders of
$t^2(b_i b_j+1)$ are nonnegative multiples of $p_{ij}$ by construction.
\end{proof}

\section{Arbitrarily deep orders at a sparse set of primes}
\label{sec:sparse}
\begin{proof}[Proof of Theorem~\ref{sh:sparse}]
Fix $K\ge4$ and put $S=\{p:v_p(n)>K/2\}$, $s=|S|$ and $e_p=v_p(n)$.
Partition the vertices according to the subset
\[
             I=\{p\in S:2v_p(a)\ge e_p\}.
\]
Within a class order them by increasing value of
\[
      d(a)=\sum_{p\in S\setminus I}
                    (e_p/2-v_p(a))\log p.
\]
Take the first and last $N$ vertices as opposite sides, where $N$
is half the class size rounded down. These sides are disjoint, so
every cross edge has the property required in the theorem.
In particular $d(a)\le d(b)$ for a left vertex $a$ and a right
vertex $b$. This uses only one ordering, regardless of $s$.

Take two left anchors $a_1<a_2$ in numerical order and any common
right neighbor for which both entries are $K$-full. Use the notation
$g,c_i,D,U_i$ and $x_b=u/v$ from Proposition~\ref{prop:shfull}.
We claim
\begin{equation}\label{sh:Dsmall}
                  \log D\le 2h(x_b)+\log 2 +d(b).
\end{equation}
Outside $S$ the part of $c_2$ there divides $u(v-u)$, by the
prime-by-prime calculation in that proposition. For $p\in I$
dividing $c_2$, $p\nmid D$ and $v_p(U_1)\ge e_p$ since
$v_p(a_1)+v_p(b)\ge e_p$. Thus this part of $c_2$ divides $u$.
The combined cost of these disjoint primes is at most
$\log|u(v-u)|\le 2h(x_b)+\log 2$.

For $p\in S\setminus I$ put $\delta_p(t)=e_p/2-v_p(t)>0$
for all vertices in the class. Then
\[
 v_p(c_2)=\max(0,\delta_p(a_1)-\delta_p(a_2)),
 \qquad
 v_p(U_1)=e_p-\delta_p(a_1)-\delta_p(b).
\]
The second equality uses strict inequality between the orders
of the two summands. Consequently
\[
 v_p(x_b)=-\min(\delta_p(a_1),\delta_p(a_2))-\delta_p(b)-v_p(D)<0 .
\]
In particular $\log v\ge d(b)$, so the remaining cost of $c_2$
is at most $d(a_1)\le d(b)\le h(x_b)$. Since $D<c_2$ this proves
\eqref{sh:Dsmall}.

Partition these neighbors further by the subset of $I$ on which
$x_b$ meets the boundary, that is, $m_p(x_b)>0$. Within one part
each prime in $I$ either meets all five points of a tuple or none.
Every prime in $S\setminus I$ is already a pole at all five.
Each prime in $I$ contributing to $R$ can thus be charged
to a quarter of its total contact. For $p\in S\setminus I$
we can save a further amount. Indeed every pole order
$m_p(x_b)$ is at least $\delta_p(b)+1/2$ by the exact expression
above. As $m_p(x_b)\ge1$,
\[
         \tfrac14 m_p(x_b)-\tfrac1{10}\delta_p(b)
                  \ge \tfrac3{20}m_p(x_b)+\tfrac1{20}\ge\tfrac15 .
\]
Summing over five points still pays the full unit cost for that
prime. Outside $S$ Proposition~\ref{prop:shfull} charges primes of
total order below four to $(2/K)\log D$. Thus for a tuple of five
neighbors $b_j$ in one part (possibly with repetition), averaging \eqref{sh:Dsmall} gives
\begin{align*}
 R &\le (3H+5\log 2)/4+(2/K)\log D-\tfrac1{10}\sum_{j=1}^5 d(b_j)\\
   &\le (3/4+4/(5K))H+
            \big(2/(5K)-1/10\big)\sum_{j=1}^5 d(b_j)+O(1)
     \le (19/20)H+O(1).
\end{align*}
Lemma~\ref{lem:cart} gives an absolute bound within each part.
The common-neighbor bound for the $K$-full edges is therefore
$O(2^{|I|})$.

Lemmas~\ref{sh:fixed} and~\ref{sh:count} bound the remaining
prime-exponent graphs by $O(N^{9/5}+\pi(K)N^{3/2})$ in total.
The $K$-full graph contributes $O(N+2^{|I|/2}N^{3/2})$.
The $N^2$ cross edges are covered, giving
$N\ll 1+\pi(K)^2+2^{|I|}$, also valid for a class of size at most
three. Summing $2N+1$ over the subsets $I\subseteq S$ and using
$\sum_I 2^{|I|}=3^s$ proves the assertion.
\end{proof}

\begin{corollary}\label{stmt:r6:15}
Assume only \eqref{sh:V}. If every shifted product of two distinct
vertices is positive and $K$-full, $K\ge4$, then the number of
vertices is $O(3^{s_K(n)})$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:15}]
There are no remaining power graphs. In each class, if $N\ge2$,
two left anchors have all $N$ right vertices as common neighbors.
Thus $N\ll 2^{|I|}$, and the same subset sum applies.
\end{proof}

\section{Comparisons on two unrelated sets}\label{sec:rect}
An individual anchor pair need not be well placed at the primes
where the shift has large order. We partition the \emph{pairs}
rather than requiring the same local order pattern on all vertices.
Only the graph of $K$-full entries is partitioned.

\begin{lemma}\label{sh:rectangle}
Assign a real number to each vertex in two finite sets $A,B$.
The product $A\times B$ partitions into rectangles $U\times V$
on each of which all numbers on the first side are strictly
smaller than all those on the second, or all are at least as large.
The partition can be chosen with
\[
          \sum_{U,V} (|U|+|V|)^{3/2}
                 \le 10(|A|+|B|)^{3/2}.
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{sh:rectangle}]
Sort the labelled disjoint union in increasing order, putting
members of $B$ first at ties. Bisect the list recursively into
lengths differing by at most one, stopping at singletons.
At each bisection, output the product of the $A$ entries in
the lower half with the $B$ entries in the upper, and the product
with halves reversed, ignoring empty products. Each pair is
output exactly where it first separates. At a node of size $z$
the output cost is at most $z^{3/2}$ by superadditivity.
At depth $j$ there are at most $2^j$ nodes, of size at most
$\lceil (|A|+|B|)/2^j\rceil$. A contributing level has
$(|A|+|B|)/2^j>1$. Summation gives the factor
$2^{3/2}/(1-2^{-1/2})<10$.
\end{proof}

\begin{proposition}\label{sh:inc}
Assume only \eqref{sh:V}. For arbitrary finite sets of positive
integers $A,B$ and any integer $K\ge4$, put $s=s_K(n)$.
The number of pairs with $ab+n$ positive and
$K$-full is
\[
       \ll (10\sqrt2)^s (|A|+|B|)^{3/2}.
\]
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{sh:inc}]
For each $p\in S=\{p:v_p(n)>K/2\}$, apply Lemma~\ref{sh:rectangle}
inside every current rectangle, comparing $v_p(a)$ with
$e_p-v_p(b)$, where $e_p=v_p(n)$. The sum of the costs grows by
at most $10^s$. Fix a resulting rectangle. There is a subset
$I\subseteq S$ for which $v_p(a)+v_p(b)\ge e_p$ throughout, and
strict inequality in the opposite direction for $p\in S\setminus I$.
At each of the latter primes choose a half-integer $h_p$ strictly
between the largest first-side value and the smallest second-side
value. Define
\[
 \delta_p(a)=h_p-v_p(a),\qquad
 \delta_p(b)=e_p-h_p-v_p(b),\qquad
 d(t)=\sum_{p\in S\setminus I}\delta_p(t)\log p .
\]
These half-integers exist because the compared quantities are
integers. Left and right vertices retain their side labels, so $d$
is defined separately on the two copies even for overlapping sets.
All the deficits are at least $1/2$.
Use the lemma once more to compare $d(a),d(b)$. After interchanging
sides where necessary, we have $d(a)\le d(b)$ throughout.
An interchange simply replaces $h_p$ by $e_p-h_p$.

Fix two distinct first-side anchors $a_1<a_2$. Use $g,c_i,D,U_i$
and $x_b=u/v$ from Proposition~\ref{prop:shfull} for common
neighbors in this rectangle. For $p\in I$ dividing $c_2$ the
inequality $v_p(a_1 b)\ge e_p$ gives $v_p(U_1)\ge e_p$, so this
part of $c_2$ still divides $u$. For $p\in S\setminus I$ one has
\[
 \begin{aligned}
 v_p(c_2)&=(\delta_p(a_1)-\delta_p(a_2))_+,\\
 v_p(U_1)&=e_p-\delta_p(a_1)-\delta_p(b),\\
 -v_p(x_b)&=\min_i\delta_p(a_i)+\delta_p(b)+v_p(D).
 \end{aligned}
\]
Here $t_+=\max(t,0)$. Thus $d(a_1)\le d(b)\le\log v$, and
the argument of \eqref{sh:Dsmall} gives
$\log D\le 2h(x_b)+\log2+d(b)$. Partition the common neighbors
by the primes in $I$ where $x_b$ meets the boundary. Inside any
one part the same charge as in Section~\ref{sec:sparse} applies.
Indeed for $p\in S\setminus I$ the pole order is at least
$\delta_p(b)+1/2$, and membership for primes of $I$ is fixed.
Hence the bound $R\le19H/20+O(1)$ for five neighbors holds
unchanged. Lemma~\ref{lem:cart} gives $O(2^{|I|})$ common neighbors.

If the final sides have sizes $u_0,v_0$ and the second-side
degrees are $d_b$, then $\sum_b d_b(d_b-1)\ll 2^s u_0^2$.
Cauchy--Schwarz gives at most
$v_0+O(2^{s/2}u_0\sqrt{v_0})$ edges. Summing uses the total cost
at most $10^{s+1}(|A|+|B|)^{3/2}$ and proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sh:robust}]
Count powers of prime exponent below $K$ directly on the original
sets, as in Section~\ref{sec:combine}. Adding Proposition~\ref{sh:inc} gives
\[
 \rho N^2\ll N^{9/5}+
       \big(\pi(K)+(10\sqrt2)^s\big)N^{3/2}.
\]
One of the two terms is at least half the required amount,
giving the claimed dependence on $\rho$. For a tuple of size at
least two take $\rho=1/2$ on two copies, and for a bipartite
example take $\rho=1$ after equalizing the sizes.

Let $L=\log X$, $l=\log L$ and $h=\log l$. For large $X$ set
$K=\lceil A L/(lh)\rceil$ with $A=100$. If $s\ge l/(2\log 200)$
then
\[
 \log |n|\ge (K/2)\log(s!)\ge
       (A/(4\log 200)-o(1))L>L
\]
by Stirling's formula evaluated at the threshold. Thus $200^s\le
L^{1/2}$ and $\pi(K)\ll L/(l^2 h)$. The result follows.
\end{proof}

\section{Distribution of the tuple bound}
The moment estimate has a stronger exponential form. It uses the
depth bound with its full prime counting factor.
\begin{corollary}\label{stmt:r6:12}
Assume the hypotheses of Theorem~\ref{thm:shprod}. There is an
absolute $c>0$ such that, uniformly for $X\ge 1$,
\[
 \frac{1}{X}\sum_{1\le |n|\le X}
  \exp\!\left(c\sqrt{M(n)}\log(2+M(n))\right)\ll 1.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:12}]
Since $\pi(t)\ll t/\log(2+t)$ for $t\ge1$, the depth bound gives
$\sqrt{M(n)}\log(2+M(n))\le C_1(1+E(n))$ for an absolute $C_1$.
With $0<cC_1<\log 2$, the contribution of the shifts of each depth
$j\ge2$ is $O(2^{-j}e^{cC_1 j})$ after division by $X$.
The geometric series converges and depths zero and one cost $O(1)$.
\end{proof}

\begin{corollary}\label{sh:tail}
Under the hypotheses of Theorem~\ref{sh:robust}, put
$G(u)=\sqrt u\,\log^2(2+u)\log\log(3+u)$. For some absolute $c>0$,
\[
 \sup_{X\ge1}\frac1X\sum_{1\le |n|\le X}
                        \exp(cG(M_*(n)))<\infty .
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{sh:tail}]
For a sufficiently large integer $u$, choose
$K=\lfloor\eta\sqrt u\log u\rfloor$ with $\eta>0$ sufficiently small.
By the prime number theorem the first term of the bound in
Theorem~\ref{sh:robust}, including its absolute implied constant,
is at most $u/2$. Hence $M_*(n)\ge u$ forces at least
$j=\lfloor\log u/(2\log 200)\rfloor$ primes of order greater
than $K/2$. Their product $d$ is at least $j!$ and
$d^{\lfloor K/2\rfloor}$ divides $n$. By the union bound the
number of such shifts divided by $X$ is at most
\[
 2\sum_{d\ge j!} d^{-\lfloor K/2\rfloor}
 \le 2\zeta(2)(j!)^{2-\lfloor K/2\rfloor}
 \le \exp(-c_0 G(u))
\]
for an absolute $c_0>0$, by Stirling. Summing over the integer
values of $M_*$ gives the assertion for $0<c<c_0$.
\end{proof}

\section{Factoring the orders and excluding rainbow cycles}\label{sec:brr}
\subsection{The second set of hypotheses}
For a nonzero rational $x=u/v\ne-1$, in lowest terms with $v>0$, set
\[
 H(x)=\log(2\max(|u|,v)),\qquad
 \mathcal P(x)=\{p:p\mid uv(u+v)\}.
\]
Only positive primes are used. For a finite set of primes $S$ put
$w(S)=\sum_{p\in S}\log p$. We make the following two assumptions.

\begin{hypothesis}[Truncated products, \textup{(V)}]\label{bb:V}
For each fixed positive integer $m$ and $\eta>0$ there exist a
nonzero polynomial $P\in\mathbb Q[X_1,\ldots,X_m]$ and a constant $C$
such that
\[
 (1-\eta)\sum_{i=1}^m H(x_i)
 \le w\left(\bigcup_{i=1}^m\mathcal P(x_i)\right)+C
 \qquad\text{if }P(x_1,\ldots,x_m)\ne0.
\]
\end{hypothesis}
\begin{hypothesis}[Uniformity, \textup{(U)}]\label{bb:U}
The numbers of rational points on smooth projective geometrically
integral curves over $\mathbb Q$ of genera five and ten are bounded
in terms of the genus.
\end{hypothesis}

Assumption (V) is the product case of truncated Vojta with marks
$0,-1,\infty$. Each prime is counted once across all coordinates.
The change of height by $\log 2$ only changes the additive constant.
At $m=5$ and $\eta=1/40$ the substitution $x_i\mapsto -x_i$
identifies this instance of (V) with \eqref{sh:V} up to an additive
constant. The later use of (V) will require other dimensions.
For $x=u/v$ as above,
\begin{equation}\label{bb:base}
 w(\mathcal P(x))\le\log|uv(u+v)|\le 3H(x),\qquad
 \log|v(u+v)|\le 2H(x).
\end{equation}
Here $\gcd(u+v,v)=1$, and each of $|u|,v,|u+v|$ is at most $e^{H(x)}$.

\subsection{A fixed exponent}
A cycle in an edge-colored graph is called rainbow if the edge colors
on the cycle are pairwise distinct. We use the even-cycle bound of
Janzer~\cite[Theorem~1.4]{Janzer}. The colors in our bipartite graph
will be the labels $ab/n$. A second graph on labels will determine
which colors we retain together.

\begin{theorem}\label{bb:fixed}
Assume \textup{(V)}. Let $k\ge2$ be an integer. For every integer
$q\ge 200k$ and every $n\ne0$, two sets of positive integers of
size at most $N$ have
\[
                     O_k(N^{1+1/k})
\]
ordered cross pairs $(a,b)$ with $ab+n$ a positive $q$th power.
More generally, the same bound holds for $A,B\subset\mathbb Q^\times$
of size at most $N$, $n,\gamma\in\mathbb Q^\times$, and the condition
$ab+n\in\gamma(\mathbb Q^\times)^q$. The constant is uniform in
$q,n,\gamma$. It suffices to use \textup{(V)} in dimensions $20$
and $400k$ with loss $1/(100k)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{bb:fixed}]
Consider the rational version. The integer assertion follows with
$\gamma=1$ by restriction. Form the bipartite graph of the indicated
pairs and label each edge by $x=ab/n$. Distinct edges at the same
vertex have distinct labels since the vertices are nonzero. The
labels are different from $0,-1$ and satisfy
$1+x=(\gamma/n)y^q$ for some $y\in\mathbb Q^\times$. Define
\[
 \mathcal C=\{p:q\nmid v_p(\gamma/n)\},\quad
 \mathcal S(x)=\{p:v_p(x)>0\},\quad
 \mathcal T(x)=\mathcal P(x)\setminus\mathcal C.
\]
At every $p\in\mathcal C$ the valuation of $1+x$ is nonzero.
Consequently $\mathcal C\subseteq\mathcal P(x)$ and
$w(\mathcal C)\le2H(x)$, by considering the numerator and denominator
of $1+x$. If $v_p(x)>0$, then $v_p(1+x)=0$, so
$\mathcal S(x)\subseteq\mathcal T(x)$. Outside $\mathcal C$, every
nonzero valuation of $1+x$ is a multiple of $q$, and any negative
valuation of $x$ is also a negative valuation of $1+x$. It follows that
\begin{equation}\label{bb:budget}
 w(\mathcal T(x)\setminus\mathcal S(x))\le 2H(x)/q,
 \qquad w(\mathcal S(x))\le H(x).
\end{equation}

Put $\lambda=1/(100k)$, and use (V) with $\eta=\lambda$.
We may discard labels of bounded height, choosing the bound in terms
of $k$ and the two constants in (V) so that the additive errors are
each less than $\lambda$ times the sum of the heights in any tuple
left under consideration. There are $O_k(1)$ discarded labels, each
on at most $N$ edges. For any $20$ labels satisfying
$w(\mathcal S(x))<H(x)/2$, the total radical weight is at most
\[
       \left(\frac2{20}+\frac12+\frac2q\right)\sum_i H(x_i)
       <(1-2\lambda)\sum_i H(x_i).
\]
Here $w(\mathcal C)\le2\min_i H(x_i)$. Thus (V) forces the polynomial
to vanish throughout the Cartesian power of these labels. Lemma~\ref{bb:grid}
bounds their number by $O_k(1)$. Discard them too.

On the remaining distinct labels put an auxiliary simple graph
joining $x$ to $y$ whenever
\[
 w(\mathcal T(x)\cap\mathcal T(y))\ge
               \frac{H(x)+H(y)}{8k}.
\]
Its chromatic number is bounded in terms of $k$. Indeed, put $r=200k$.
On any $r$ ordered edges of this graph, the union of all boundary
primes has weight at most
\[
 \left(1+\frac2q+\frac{1}{r}-\frac1{8k}\right)
     \sum_{i=1}^r\big(H(x_i)+H(y_i)\big)
 <(1-2\lambda)\sum_{i=1}^r\big(H(x_i)+H(y_i)\big).
\]
The common set $\mathcal C$ contributes at most $1/r$ times the
sum, and the intersection is subtracted within each pair before
taking the union over pairs. Hence the polynomial in (V) for $2r$
variables vanishes on all such choices. Lemma~\ref{bb:grid}
applies to every nonempty subgraph. If the maximum of the
degrees in the individual variables of that polynomial is $d$,
each nonempty subgraph has a vertex of degree at most $d$. Successive removal
and greedy coloring in reverse order require at most $d+1$ colors.

Keep one auxiliary color class at a time, retaining the original
proper edge coloring by the individual labels $x$. In this subgraph
there cannot be a cycle of length $2k$ having pairwise different labels.
Indeed, index such a cycle by
$x_{2i-1}=a_i b_i/n$ and $x_{2i}=a_{i+1}b_i/n$, with $a_{k+1}=a_1$.
Then
\[
 \prod_{i=1}^k x_{2i-1}=n^{-k}\prod_{i=1}^k a_i b_i
   =\prod_{i=1}^k x_{2i}.
\]
Taking valuations gives $\sum_{j=1}^{2k}(-1)^j v_p(x_j)=0$. Every prime in $\mathcal S(x_i)$ must therefore occur
with nonzero valuation in some other label $x_j$, and lies in
$\mathcal T(x_i)\cap\mathcal T(x_j)$. Since the labels are distinct
and lie in one auxiliary class, we obtain the contradiction
\[
 \frac12\sum_i H(x_i)
 \le\sum_i w(\mathcal S(x_i))
 \le 2\sum_{i<j} w(\mathcal T(x_i)\cap\mathcal T(x_j))
 \le\frac{2(2k-1)}{8k}\sum_i H(x_i).
\]
The final coefficient is $1/2-1/(4k)$.
By Janzer's theorem, a properly edge-colored graph on at most
$2N$ vertices with no rainbow $2k$-cycle has $O_k(N^{1+1/k})$
edges. Both sides of our bipartite graph are treated as labelled
copies even when they overlap. Thus it is a simple graph and
the theorem applies within each auxiliary class. Summing over
the bounded number of classes and adding the discarded edges proves
the bound.
\end{proof}

\subsection{Two orientations of a star}
The next estimate permits arbitrary exponents on the edges. Write
$L=w(\{p:p\mid n\})=\log\operatorname{rad}(|n|)$ and
$V(c)=\sum_{p\mid c,\,p\nmid n}\log p$ for a positive integer $c$.
\begin{lemma}\label{bb:star}
Assume \textup{(V)} in dimension $m\ge 10$ with loss $1/20$.
On subsets of positive integers of size at most $N$ take any
bipartite collection of pairs with $ab+n=y_{ab}^{q_{ab}}$,
$y_{ab}$ a positive integer and $q_{ab}\ge 10$ an integer.
Except for $O_m(N)$ pairs, one has simultaneously
\[
 H(ab/n)\le \frac{10L}m,\qquad
 \sum_{\substack{p\mid n\\q_{ab}\nmid v_p(n)}}\log p
 \le\frac{20L}m .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{bb:star}]
Fix a row $a$ and consider the pairs in that row with
$H(x)>10L/m$ and $V(b)\le H(x)/2$, where $x=ab/n$.
The labels are distinct within a row. For any $m$ of them,
with repetitions allowed, we have
\[
 w\left(\bigcup_i\mathcal P(x_i)\right)
 \le L+V(a)+\sum_i\left(V(b_i)+H(x_i)/q_{ab_i}\right).
\]
Indeed, away from the shift the numerator of $x_i$ contributes
only primes of $a b_i$, the denominator is a unit, and each
prime of the numerator of $1+x_i$ occurs to order at least $q_{ab_i}$.
Here $V(a)\le\min_i H(x_i)$, since all prime factors away from $n$
survive reduction. The displayed bound is at most
$(1/10+1/m+1/2+1/10)\sum_i H(x_i)\le (4/5)\sum_i H(x_i)$.
On removing a bounded number of rationals of bounded height, (V)
forces the exceptional polynomial to vanish on the $m$th Cartesian
power of this row subset. Indeed, if $\eta=1/20$ the gap
$1-\eta-4/5=3/20$ absorbs $|C|$ once each retained height is
greater than $20|C|/(3m)$. Lemma~\ref{bb:grid} then bounds the size
by $O_m(1)$, and only $O_m(1)$ labels have smaller height.
The same argument in columns bounds the pairs with $H(x)>10L/m$
and $V(a)\le H(x)/2$ by $O_m(1)$ per column.
Every pair with $H(x)>10L/m$ was counted, because
$V(a)+V(b)\le\log |u|\le H(x)$ for $x=u/v$ in lowest terms.
This proves the first assertion. Every prime in the second sum
occurs in the numerator or denominator of $1+x$, of combined log
size at most $2H(x)$. This proves the second assertion as well.
\end{proof}

\begin{corollary}\label{bb:concentrate}
Under the assumptions of Lemma~\ref{bb:star} with $m>20$, if
$|n|>1$, there is a prime $p\mid n$ such that $q_{ab}\mid v_p(n)$
on at least $(1-20/m)$ times the number of pairs left after the
$O_m(N)$ deletions. For $|n|=1$ there are only $O_m(N)$ pairs.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{bb:concentrate}]
Let $\mathcal E$ denote the surviving edges. For $L>0$ reverse
the order of summation in Lemma~\ref{bb:star} to obtain
\[
 \sum_{p\mid n}\frac{\log p}{L}
     \#\{(a,b)\in\mathcal E:q_{ab}\mid v_p(n)\}
       \ge (1-20/m)|\mathcal E|.
\]
The weights sum to one, so a prime achieves at least this average. When $L=0$ the first assertion
is impossible since $H(x)>0$.
\end{proof}

\section{Incidences, extremal sizes and tails}\label{bb:all}
\begin{lemma}[Simultaneous square and cube roots]\label{bb:roots}
Under \textup{(U)}, for $(q,s)=(2,4)$ or $(3,3)$ and distinct
positive integers $a_1,\ldots,a_s$, the number of positive integers
$b$ for which each $a_i b+n$ is a positive $q$th power is bounded
by an absolute constant.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{bb:roots}]
Over $F=\overline{\mathbb Q}(b)$ the classes of $L_i=a_i b+n$
are independent in $F^\times/F^{\times q}$. In fact,
$v_{b=-n/a_i}(\prod_j L_j^{e_j})=e_i$ since $n\ne0$ and the
anchors are distinct. A $q$th power forces every $e_i$ to be
divisible by $q$. As $F$ contains the $q$th roots of unity, Kummer
theory gives $[F(L_1^{1/q},\ldots,L_s^{1/q}):F]=q^s$.
The coordinate algebra for $y_i^q=L_i$ is free of rank $q^s$
over $\overline{\mathbb Q}[b]$ by the monomial basis with all
exponents less than $q$. It embeds into its generic fiber,
which by the degree calculation is a field. The resulting
smooth projective model over $\mathbb Q$ is geometrically integral.

At the zero of a single $L_i$ all other forms are units and
have $q$th roots in the completed geometric local field by Hensel's
lemma. Adjoining the root of $L_i$ has ramification index $q$.
At infinity each ratio $L_j/L_1$ is a unit, so the pole of $L_1$
again gives index $q$. There is no other ramification. Each of
the $s+1$ branch points thus has $q^{s-1}$ geometric points above it.
Riemann--Hurwitz yields
\[
 2g-2=-2q^s+(s+1)q^{s-1}(q-1)
     =\begin{cases}8 &(q,s)=(2,4),\\18 &(q,s)=(3,3).\end{cases}
\]
The roots of all entries are nonzero, hence the diagonal Jacobian
in the $y_i$ is invertible. Each admissible $b$ therefore lifts to
a rational point of the smooth model. Distinct $b$ give distinct
points. The genera are five and ten, so \textup{(U)} applies.
\end{proof}

\begin{theorem}\label{bb:edges}
Assume \textup{(V)} and either \textup{(U)} or
Hypothesis~\ref{sh:U2}. Set $\beta=1/4$ in the first case and
$\beta=1/5$ in the second. For each integer $k\ge2$, two sets of
positive integers of size at most $N$ have
\[
 \ll_k N^{2-\beta}+D(n)N^{1+1/k}
\]
cross pairs with $ab+n$ a positive perfect power. If only pairs
equipped with a prime exponent at least $200k$ are counted,
\textup{(V)} alone gives $O_k(N+D(n)N^{1+1/k})$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{bb:edges}]
Assign one prime exponent to each pair representing a perfect power,
choosing any prime for a value of one. For the edges with assigned
exponent at least $200k$, apply Corollary~\ref{bb:concentrate} with
$m=40$. At least half the surviving edges have their prime exponent
among the divisors of one $v_p(n)$, so there are at most $D(n)$
choices on that half. Apply Theorem~\ref{bb:fixed} to each choice.

When $|n|=1$, Corollary~\ref{bb:concentrate} already bounds all
these edges by $O(N)$. This proves the large-exponent assertion.

For a fixed prime $5\le q<200k$, (V) implies \eqref{sh:V} as
shown in Section~\ref{sec:brr}. Lemmas~\ref{sh:fixed}
and~\ref{sh:count} with $s=2$ bound its graph by $O(N^{3/2})$.
For $q=2,3$ apply Lemma~\ref{sh:count} with the anchor counts of
Lemma~\ref{bb:roots} under (U) or Lemma~\ref{sh:fixed} under
Hypothesis~\ref{sh:U2}. Cubes cost $O(N^{5/3})$ in both cases.
Squares cost $O(N^{7/4})$ and $O(N^{9/5})$, respectively.
The total for all primes below $200k$ is $O_k(N^{2-\beta})$.
\end{proof}

\subsection{A construction for both signs}
For large $X$ write $L(X)=\log\log X/\log\log\log X$.
In contrast to prescribing an exponent for each pair as in
Proposition~\ref{sh:any}, a geometric progression needs only one
exponent for each possible sum of indices.

\begin{lemma}\label{bb:construct}
Let $\sigma=\pm1$, $j\ge2$ an integer, and $0<\xi<1/j$ fixed.
For every sufficiently large $X$, with $N=\lfloor(1/j-\xi)L(X)\rfloor$,
there exists an integer $t\ge1$ such that
\[
 \max(t^j,2^Nt)\le X,\qquad
 t^j(2^r+\sigma)\text{ is a positive perfect power}\quad(j\le r\le jN).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{bb:construct}]
Put $b_s=2^s+\sigma$ for $j\le s\le jN$. Use the first
$jN-j+1$ primes coprime to $j$, assigning one $q_s$ to each index.
For $Q=\prod_s q_s$ the Chinese remainder theorem gives integers
$0\le e_s<Q$ such that
$je_s\equiv-\delta_{sr}\pmod{q_r}$ for every $r$, with
$\delta_{sr}$ the Kronecker delta. Taking $t=\prod_s b_s^{e_s}$ gives
\[
 t^j(2^r+\sigma)
     =\left(\prod_s b_s^{(je_s+\delta_{sr})/q_r}\right)^{q_r}.
\]
All the exponents in the product are nonnegative integers.
Since $\log b_s\le(s+1)\log2$, we have
$\log\max(t^j,2^Nt)\ll_j N^2Q$. The prime number theorem gives
$\log Q=(j+o(1))N\log N$ as only finitely many primes are excluded.
Consequently
\[
 \log\log\max(t^j,2^Nt)
 \le \log Q+2\log N+O_j(1)
 = (1-j\xi+o(1))\log\log X.
\]
For large $X$ this is less than $\log\log X$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bb:main}]
Using two copies of a set of size $N$ or two sides truncated to
size $N$ gives at least $N(N-1)$ good pairs. For $N$ sufficiently
large in terms of $k$, Theorem~\ref{bb:edges} implies
$N^{1-1/k}\ll_k D(n)$ since $N^{2-\beta}=o(N^2)$.
Including the bounded values of $N$, this gives
$M(n)+M_{\rm bi}(n)\ll_k(1+D(n))^{k/(k-1)}$.
Take $k$ so large that $1/(k-1)\le\epsilon$.
If $1\le |n|\le X$ and $d=D(n)>0$, choose $p$ attaining $d$.
The $i$th smallest prime divisor of $v_p(n)$ is at least $i+1$,
so $(d+1)!\le v_p(n)\le(\log X)/\log 2$.
Stirling's formula gives $D(n)\ll\log\log X/\log\log\log X$.

Thus each maximum in Theorem~\ref{bb:main} is
$O_\epsilon(L(X)^{1+\epsilon})$. For the reverse inequality take
$j=2$ in Lemma~\ref{bb:construct}, $a_i=2^it$ for $1\le i\le N$
and $n=\sigma t^2$. Every $a_i a_{i'}+n=t^2(2^{i+i'}+\sigma)$
is a positive perfect power, including when $i=i'$. The same set
works on both sides in the bipartite problem. Every maximum is at
least $\lfloor(1/2-\xi)L(X)\rfloor$. Since
$\log L(X)/\log\log\log X\to1$, the lower limit of each ratio
is at least one and its upper limit is at most $1+\epsilon$
for every fixed $\epsilon>0$.
\end{proof}

\begin{corollary}\label{bb:tail}
Under the hypotheses of Theorem~\ref{bb:main}, for each $0<\delta<1$ and all sufficiently
large $Y$ depending on $\delta$, uniformly in $X\ge1$,
\[
 \frac1X\#\{1\le |n|\le X:\max(M(n),M_{\rm bi}(n))\ge Y\}
 \ll \exp\!\left(-\exp(Y^{1-\delta})\right).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{bb:tail}]
Take $1/(1+\epsilon)>1-\delta/2$. If $M_*(n)\ge Y$,
Theorem~\ref{bb:main} gives $1+D(n)\gg_\epsilon Y^{1/(1+\epsilon)}$,
and hence $D(n)\ge Y^{1-\delta/2}$ for large $Y$. Some prime $p$ has
$v_p(n)\ge (D(n)+1)!\ge 3\exp(Y^{1-\delta})$ for large $Y$.
With $r=\lceil3\exp(Y^{1-\delta})\rceil$, summing over multiples
of $p^r$ gives an upper bound $2\sum_{j\ge2}j^{-r}\ll 2^{-r}$.
\end{proof}

\section{A common divisor of many prime orders}\label{bb:many}
For a set $S$ of prime divisors of $n$ put
\[
 L_S=\sum_{\substack{p\mid n\\p\notin S}}\log p .
\]
We need a bound that grows more slowly than $\exp(c|S|)$ for
every fixed $c>0$. Related methods include Goel's rank argument
for contacts~\cite[Lemma~2.4]{Goel} and the product interpolation
for sums of powerful numbers in~\cite[Lemma~2.1 and \S3]{JRG}.
The general rank estimate in Appendix~D of the companion
paper on the generalized Fermat equation~\cite{compVI} also applies
to a single row after its fixed contacts have been removed.
We give the direct argument to make the dependence on the two
orientations explicit. Here we group labels according to their largest primes in $S$
and keep the contributions outside $S$ in the same height estimate.

\begin{lemma}\label{bb:compression}
Assume \textup{(V)} and let $\alpha,\epsilon>0$. For a bipartite
collection of pairs as in Lemma~\ref{bb:star}, with $q_{ab}\ge10$, we have
\begin{equation}\label{bb:iter}
 \#\{(a,b): H(ab/n)>\alpha L_S\}
       \ll_{\alpha,\epsilon}N\exp(\epsilon |S|).
\end{equation}
The estimate is uniform in $n$, $S$, and the exponents.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{bb:compression}]
In one row $a$ keep the labels $x=ab/n$ satisfying the height
inequality and $V(b)\le H(x)/2$. Put $s=|S|$ and choose
$0<\lambda<1/4$ so that $2\lambda\log(e/(2\lambda))<\epsilon/2$.
For $t=\lceil\lambda s\rceil$, record the $t$ largest primes in
$\mathcal P(x)\cap S$, or all of them if fewer occur. For
$s\ge1/\lambda$, $t\le2\lambda s<s/2$, so the number of possible
records is bounded by
\[
 \sum_{i=0}^t\binom si
     \le (s+1)(es/t)^t
     \le (s+1)\exp(2\lambda s\log(e/(2\lambda)))
     \ll_\epsilon \exp(\epsilon s).
\]
The second inequality uses monotonicity of $u\log(es/u)$ on
$(0,s]$. Smaller $s$, including zero, admit the same bound after
adjusting the constant.

Fix one nonempty record class and let $H_0$ be the smallest
height in it. By \eqref{bb:base} the recorded primes have weight
at most $3H_0$. If there are $t>0$ recorded primes, every
unrecorded prime of $S$ occurring in the class is smaller than all
$t$ recorded primes. Its logarithm is therefore at most $3H_0/t$.
There are at most $s$ such primes. With an incomplete record or
$s=0$ there are none. Hence the union of all contacts in $S$
over the class has weight at most $3(1+1/\lambda)H_0$.

For any $m$ labels $x_i=ab_i/n$ in the class the primes dividing
$n$ outside $S$ cost at most $L_S<H_0/\alpha$. As in the row
estimate of Lemma~\ref{bb:star}, $V(a)\le H_0$, and the remaining
cost for each label is at most
$V(b_i)+H(x_i)/q_{ab_i}\le 3H(x_i)/5$. Thus
\[
 w\left(\bigcup_i\mathcal P(x_i)\right)
   \le \big(3(1+1/\lambda)+1/\alpha+1\big)H_0
        +\tfrac35\sum_i H(x_i).
\]
Choose a fixed integer $m>5(3(1+1/\lambda)+1/\alpha+1)$.
The right side is at most $(4/5)\sum_i H(x_i)$, since each height
is at least $H_0$. With loss $1/20$ in (V), delete all labels of
height at most $20|C|/(3m)$. Only $O_{\alpha,\epsilon}(1)$ such
rationals exist. On the remaining Cartesian power the exceptional
polynomial vanishes identically, so Lemma~\ref{bb:grid} gives a
bounded number of retained labels as well.

The labels in each row are distinct. Thus this orientation costs
$O_{\alpha,\epsilon}(N\exp(\epsilon s))$. Interchanging the sides
bounds the column contribution with $V(a)\le H(x)/2$ by the same
quantity. Since $V(a)+V(b)\le H(x)$, these two counts cover all
the required edges.
\end{proof}

\begin{theorem}\label{bb:gcd}
Assume the hypotheses and notation of Theorem~\ref{bb:edges}.
Fix $C>0$, $0<\rho\le1$, $0\le\tau<\beta$ and $0<\delta<1-\tau$.
Suppose at least $\rho N^{2-\tau}$ pairs from two sets of size
at most $N$ give positive perfect powers after shifting by $n$.
For $N$ sufficiently large in terms of the fixed parameters there
is a set $S$ of distinct prime divisors of $n$ such that
\[
   |S|\ge C\log N,\qquad
   \omega\left(\gcd_{p\in S}v_p(n)\right)\ge N^{1-\tau-\delta}.
\]
In particular, if $M_*(n)\ge N$, one may take $\tau=0$ and
$\rho=1/2$ for $N\ge2$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{bb:gcd}]
Choose an integer $k\ge2$ with $1/k<\delta/4$. Assign a prime
exponent to each qualifying edge. By the proof of
Theorem~\ref{bb:edges} those below $200k$ account for
$O_k(N^{2-\beta})$ edges. Since $\tau<\beta$, after deleting them
there remain at least $(\rho/2)N^{2-\tau}$ edges for large $N$.
Write $q_{ab}$ for the retained exponents and $E_S$ for the edges
on which $q_{ab}\mid v_p(n)$ at every prime $p\in S$.

Fix $0<\alpha<1/6$ so small that
$C\log(1/(1-3\alpha))<\delta/4$.
For $|S|\le C\log N$, Lemma~\ref{bb:compression} with
$\epsilon=1/(4C)$ shows that $O_{\alpha,C}(N^{5/4})$ edges have
$H(ab/n)>\alpha L_S$. Suppose
\begin{equation}\label{bb:ind}
                   |E_S|\ge(\rho/2)N^{2-\tau-\delta/4}.
\end{equation}
As $\tau<1/4$ and $\delta<1$, this exceptional count is at most
$\alpha|E_S|$ for large $N$. In particular $L_S>0$, since all
heights are positive. For each remaining edge, every prime with
$q_{ab}\nmid v_p(n)$ has $v_p(1+ab/n)\ne0$. By \eqref{bb:base}
the weight of such primes outside $S$ is at most $2H(ab/n)\le
2\alpha L_S$. Averaging over primes dividing $n$ outside $S$ gives
\[
 \sum_{\substack{p\mid n\\p\notin S}}
 \frac{\log p}{L_S}|E_{S\cup\{p\}}|
 \ge (1-2\alpha)(1-\alpha)|E_S|
 \ge (1-3\alpha)|E_S|.
\]
Choose one prime attaining at least the last bound.

Starting at $S=\varnothing$, after $s$ selections the resulting
edge count is at least $(\rho/2)N^{2-\tau}(1-3\alpha)^s$.
For $s\le\lceil C\log N\rceil$,
\[
 (1-3\alpha)^s\ge(1-3\alpha)N^{-C\log(1/(1-3\alpha))}
                  \ge N^{-\delta/4}
\]
for large $N$. This verifies \eqref{bb:ind} inductively, and before
each selection $|S|\le C\log N$. After $\lceil C\log N\rceil$
selections Theorem~\ref{bb:fixed} bounds the number of edges
carrying any particular exponent by $O_k(N^{1+1/k})$. Hence the
number of distinct retained primes $q_{ab}$ is at least
\[
  c_{k,\rho} N^{1-\tau-\delta/4-1/k}\ge N^{1-\tau-\delta}
\]
for large $N$, with $c_{k,\rho}>0$. Each divides all the selected
valuations. For a tuple use two copies, with $N(N-1)\ge N^2/2$
pairs. A complete bipartite example can be restricted to two
sides of size $N$.
\end{proof}

\section{Sharp constants along a rational multiplicative ray}
Assume a single $abc$ estimate for some $1<\kappa<4/3$, namely
\begin{equation}\label{bb:abc}
 c\le C_\kappa\operatorname{rad}(abc)^\kappa
 \quad\text{for }a+b=c,\quad a,b,c\in\mathbb Z_{>0},\quad\gcd(a,b)=1.
\end{equation}
For instance, $\kappa=10/9$ suffices.
Fix $\sigma\in\{-1,1\}$. Let $G_\sigma(X)$ be the maximum number
of distinct positive indices $s$ such that
\begin{equation}\label{bb:ray}
             T\big((u/v)^s+\sigma\big)
           \quad\text{is a positive integral perfect power},
\end{equation}
with a common integer $1\le T\le X$ and coprime integers $u>v>0$.
The ratio, the multiplier and the set of indices can all vary with
$X$. There is no height bound on the values in \eqref{bb:ray}.

\begin{theorem}\label{bb:sharp}
Assume \eqref{bb:abc} for one fixed $1<\kappa<4/3$. Then
\[
                       G_\sigma(X)\sim L(X).
\]
More generally, fix an integer $j\ge2$. Consider sets of distinct
positive integers of the form $a_i=t(u/v)^{d_i}$ with $u>v>0$ coprime and $d_i$
distinct positive integers, $t$ a positive integer, and $t^j\le X$.
Require the product of any $j$ distinct vertices, shifted by
$\sigma t^j$, to be a positive perfect power. Their maximum size is
\[
                      (1/j+o(1))L(X).
\]
This asymptotic continues to hold if repetitions of vertices are
also tested or if all the vertices are required to be at most $X$.
The lower estimates are unconditional.
\end{theorem}

\begin{lemma}\label{bb:prime}
Under \eqref{bb:abc}, let $B_r=u^r+\sigma v^r$ with $u,v$ as
in \eqref{bb:ray}. Fix $\theta$ with $1/2<\theta<2/\kappa-1$.
Uniformly in $u,v,\sigma$, for all sufficiently large $r$,
\begin{equation}\label{bb:simple}
 \sum_{p:\,v_p(B_r)=1}\log p\ge\theta r\log u.
\end{equation}
For all positive $s<r$,
\begin{equation}\label{bb:gcdpowers}
 \log\gcd(B_r,B_s)\le(\gcd(r,s)+1)\log u\le(r/2+1)\log u.
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{bb:prime}]
Use $u^r+v^r=B_r$ for $\sigma=1$ and $B_r+v^r=u^r$ for $\sigma=-1$.
Both sums are primitive, their largest term is at least $u^r$,
and $\operatorname{rad}(uv)\le u^2$. Consequently
\[
 \log\operatorname{rad}(B_r)
 \ge (r/\kappa-2)\log u-O_\kappa(1),\qquad
 \log B_r\le (r+1)\log u.
\]
At a prime with order $e\ge1$ the coefficient $2-e$ is at most
the indicator of $e=1$. Therefore the sum in \eqref{bb:simple}
is at least
\[
 2\log\operatorname{rad}(B_r)-\log B_r
 \ge ((2/\kappa-1)r-5)\log u-O_\kappa(1).
\]
Since $\log u\ge\log2$, the claimed lower bound is uniform.

Write $d=\gcd(B_r,B_s)$ and $g=\gcd(r,s)$. If $d>1$, then $u$
and $v$ are both invertible modulo $d$. The ratio $u/v$ has
$r$th and $s$th powers equal to $-\sigma$ there. By B\'ezout's
identity its $g$th power is $1$ or $-1$, so $d$ divides one of
$u^g-v^g,u^g+v^g$. Thus $d\le 2u^g\le u^{g+1}$, also true for
$d=1$. Since $g$ is a proper divisor of $r$, $g\le r/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bb:sharp}]
Choose $r_0$ large enough for Lemma~\ref{bb:prime} to apply with
$\theta r>r/2+1$ for all $r\ge r_0$.
Choose a finite set $I$ of $M$ indices satisfying \eqref{bb:ray}.
For each $s\in I$ choose a prime exponent $q_s$ witnessing that
$T B_s/v^s$ is a perfect power. For every
$r\in I$ with $r\ge r_0$ and every smaller $s\in I$ there is
a simple prime of $B_r$ not dividing $B_s$, by
\eqref{bb:simple} and \eqref{bb:gcdpowers}. It does not divide $v$.
The orders of $T B_r/v^r$ and $T B_s/v^s$ at $p$ are $v_p(T)+1$
and $v_p(T)$, respectively. Thus $q_r\mid v_p(T)+1$
and $q_s\mid v_p(T)$,
so $q_r=q_s$ is impossible.
Thus all prime exponents chosen for the large indices are distinct.

We next select one simple prime that avoids almost all earlier
terms. Put $r=\max I\ge M$. Uniformly in $I$ we have
\[
         \sum_{\substack{s\in I\\s<r}}\frac{\gcd(r,s)}r
                          \le 2\sqrt M.
\]
Indeed, for each $d=r/\gcd(r,s)\le\sqrt M$ there are at most $d$
possible smaller indices, each contributing $1/d$. Larger $d$
give at most $\sqrt M$ in total. By \eqref{bb:gcdpowers} this gives
\[
 \sum_{p:\,v_p(B_r)=1}\log p\,
       \#\{s\in I:s<r,\ p\mid B_s\}
          \le (2r\sqrt M+M)\log u .
\]
Dividing by the sum in \eqref{bb:simple} gives a weighted mean of
at most $(2\sqrt M+M/r)/\theta$ for large $M$. Some simple prime
$p$ of $B_r$ thus occurs at $O(\sqrt M)$ earlier indices.
Now $v_p(T)+1$ is divisible by $q_r$, so $v_p(T)>0$.
For every earlier $s\ge r_0$ for which $p\nmid B_s$ the prime $q_s$
divides $v_p(T)$. Consequently $v_p(T)$ is a positive multiple
of the product of $h=M-O(\sqrt M)$ distinct primes. Thus
$v_p(T)\ge(h+1)!$. Since $\log X\ge\log T\ge v_p(T)\log 2$,
Stirling's formula gives
\[
 \log\log X\ge\log((h+1)!)+\log\log2
             \ge(1-o(1))M\log M .
\]
For any fixed $\xi>0$, taking $M\ge(1+\xi)L(X)$ would give
$M\log M\ge(1+\xi+o(1))\log\log X$, a contradiction for large $X$.
This argument bounds all finite choices of $I$ uniformly.

For the product assertion arrange $d_1<\cdots<d_N$. Their sums
over $j$ distinct indices assume at least $j(N-j)+1$ values for
$N\ge j$. Start with $(1,\ldots,j)$ and increase the rightmost
index one step at a time until it reaches $N$, then the preceding
index until it reaches $N-1$, and so on. Each step strictly
increases the sum. Apply \eqref{bb:ray} with $T=t^j$ to these sums.
We deduce $j(N-j)+1\le G_\sigma(X)$, giving the upper
bound for fixed $j$. If $N<j$ the result is immediate.

For the lower bound choose $0<\xi<1/j$ and take $t,N$ from
Lemma~\ref{bb:construct}. Set $u=2$, $v=1$ and $d_i=i$. Every
sum of $j$ indices, allowing repetitions, lies between $j$ and $jN$.
The shifted product with that sum $r$ is exactly $t^j(2^r+\sigma)$.
All vertices are at most $X$, and $T=t^j\le X$ also supplies
$jN-j+1$ distinct indices in \eqref{bb:ray}. Letting $\xi\downarrow0$
proves both lower limits.
\end{proof}

\section{Conclusions}
The fixed fivefold controls sparse sets of large orders. The bound
in terms of $D(n)$ and the common divisor in Theorem~\ref{bb:gcd}
use dimensions depending on the desired precision. The constant
$1/2$ for pairs in Theorem~\ref{bb:sharp} requires a shift tied to
the geometric progression. For unrestricted tuples even the optimal
power of $\log\log\log X$ remains open.

\section{Code and reproducibility}
The arguments are symbolic. Lemma~\ref{bb:construct} specifies
the primes and congruences for the lower examples. No finite
enumeration or numerical certificate enters a proof.
The directory \path{XIIa/} in the common Zenodo supplement~\cite{data},
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981},
records this scope. This article requires no executable code.

\section*{Use of artificial intelligence}
ChatGPT and Codex assisted with literature searches, exploration and
review of arguments, and editing of the exposition.

\end{document}